\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Observational hierarchy and information loss}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Observational Hierarchy and Information Loss in Structural Realizability},
  pdfkeywords={Rational points, large fields, canonical dimension, Frobenius, Brauer groups}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\OO}{\mathcal O}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\cdim}{\operatorname{cdim}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\sm}{\mathrm{sm}}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Observational Hierarchy and Information Loss\\in Structural Realizability}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Which field extensions carry a point of a given scheme? Over any number field we construct families with identical answers on all algebraic extensions, all large extensions and all extensions of every completion. Fix any integer \(a\ge1\). The observations can be chosen so that the minimum dimension of a scheme giving the full set of answers ranges over exactly the integers \(n\ge a\). Even at a fixed \(n\ge a+2\), the minimum number of top-dimensional components in a dimension-minimizing presentation can be arbitrarily large.

We explain this loss of information through three successive enlargements of the point predicate. Laurent series give the least proper enlargement, closure of the number-field locus recovers the least finite \'etale enlargement, and Frobenius support determines a greatest predicate with that support. All three inclusions can be strict for one smooth affine integral curve.

\end{abstract}



\section{Introduction}\label{sec:intro}

Suppose that a finite system of polynomial equations and inequations describes a structure over a field \(k\). For each extension \(K/k\) one can ask whether that structure is realizable over \(K\). A finite disjunction of such questions amounts to asking whether a finite-type \(k\)-scheme has a \(K\)-point. How much of this information survives if the testing fields are restricted? In particular, can one bound the dimension needed to give all the original answers?

For a finite-type \(k\)-scheme \(X\) write
\[
 P_X(K)=[X(K)\ne\varnothing], \qquad
 d_k(P_X)=\min\{\dim Y:P_Y=P_X\}\quad (X\ne\varnothing).
\]
Brackets denote truth values. The minimum runs over all finite-type \(k\)-schemes, with equality required over \emph{every} extension of \(k\). We call \(d_k\) the intrinsic dimension. A presentation of \(P_X\) is any \(Y\) giving this same predicate. Write \(P\le Q\) for implication on all extensions. Joins and meets are represented by disjoint unions and products. We allow reducible, nonreduced and nonseparated schemes. Reduction does not affect the answers.

Write \(1\) for the predicate true on every extension. We study three enlargements of \(P_X\). The first two are defined over any field of characteristic zero by
\begin{align}
 H_X(K)&=P_X(K((t))),\label{eq:hk}\\
 R_X(K)&=[X(E)\ne\varnothing\ \text{for some finitely generated regular } E/K].
 \label{eq:rk}
\end{align}
Here regular means that \(K\) is algebraically closed in \(E\), and \(E=K\) is allowed. A predicate is proper or finite \'etale if it admits a presentation of that kind. A field is \emph{large} if every smooth geometrically integral curve over it with a rational point has infinitely many rational points.

For number fields there is also a predicate \(S_X\) defined by a finite Galois group in Section~\ref{sec:frob}. A model here means a finite-type scheme over a nonempty open of \(\Spec\OO_k\) with specified generic fiber. The \emph{good-prime support} consists of the finite places where the model has a residue-field point, up to changes at finitely many places.

\begin{theorem}[Observation hierarchy]\label{thm:hier}
Over a number field \(k\), every finite-type \(X\) satisfies
\begin{equation}\label{eq:chain}
                     \boxed{\quad P_X\ \le\ H_X\ \le\ R_X\ \le\ S_X.\quad}
\end{equation}
\begin{enumerate}
\item \(H_X\) is the least proper predicate above \(P_X\). Two predicates agree on all large extensions of \(k\) if and only if their proper hulls agree.
\item \(R_X\) is the least finite \'etale predicate above \(P_X\). Its locus on intermediate fields of \(\bar k/k\) is the closure of the finite extensions carrying an \(X\)-point, in the topology of finite Galois restrictions.
\item \(S_X\) is finite \'etale and is the greatest finite-type predicate with the same good-prime support as \(X\). For any two models with the same support, there is a finite set of places, depending on the pair, outside which their answers agree over \emph{every} extension of the residue field.
\end{enumerate}
All three inequalities can be strict for a single smooth affine integral curve over \(\Q\).
\end{theorem}

We next give a quantitative form of information loss. Throughout, a conic is smooth and projective. We write \(\N=\{1,2,\ldots\}\) and \(\Delta(B)\) for the places at which a conic \(B\) over a number field has no point.

\begin{theorem}[Fixed observations and variable dimension]\label{thm:main}
Let \(k\) be a number field, \(B/k\) a nonsplit conic and \(a\ge1\) an integer. Put
\[
        b=\begin{cases}
                  a+1 & \text{if }|\Delta(B)|\ge4,\\
                  2a & \text{if }|\Delta(B)|=2 .
           \end{cases}
\]
There is a smooth projective geometrically integral \(W/k\) with
\(d_k(P_W)=\dim W=a\), and there are smooth finite-type \(k\)-schemes \(X_I\) indexed by the finite subsets \(I\subset\N\), including \(\varnothing\), with the following properties.
\begin{enumerate}
\item \(H_{X_I}=P_W\) and \(R_{X_I}=S_{X_I}=1\). In particular \(P_{X_I}=P_W\) on all large extensions.
\item On every algebraic extension of \(k\), and on every field extension of each completion \(k_v\), one has \(P_{X_I}=P_W=P_B\).
\item On the full class of extensions one has
\begin{equation}\label{eq:order}
       P_{X_I}\le P_{X_J}\ \Longleftrightarrow\ J\subseteq I,
          \qquad d_k(P_{X_I})=b+|I|.
\end{equation}
\end{enumerate}
Each of \(P_W\) and the \(P_{X_I}\) has a geometrically integral affine presentation admitting a flat integral model over \(\OO_k\) with a point over every residue field.
\end{theorem}

The two thresholds in Theorem~\ref{thm:main} describe the constructions. For a prescribed \(B\) with just two ramified places we do not rule out dimensions strictly between \(a\) and \(2a\). For the next statement we are free to choose \(B\).

\begin{cor}[Exact range at fixed observations]\label{cor:range}
For every number field \(k\) and integer \(a\ge1\) there is a single set of answers on all large extensions, all algebraic extensions and all extensions of all \(k_v\), for which the possible intrinsic dimensions are exactly
\[
                             a,\ a+1,\ a+2,\ \ldots .
\]
For each fixed \(n\ge a+2\) and every \(r\ge1\) these same data occur for a predicate of intrinsic dimension \(n\) whose minimum number of \(n\)-dimensional irreducible components among presentations of dimension \(n\) is \(r\). All these examples admit the affine models of Theorem~\ref{thm:main}.
\end{cor}

Choose a conic ramified at exactly four finite places, which exists by the classification of quaternion algebras. Then \(W\) supplies the endpoint \(a\), and the \(X_I\) supply every larger integer. A smaller dimension is impossible because the large-field answers determine \(H_X=P_W\) and \(d_k(H_X)\le d_k(P_X)\) by Theorem~\ref{thm:proper}. The component count follows from Proposition~\ref{prop:count} below.

\paragraph{Method.}
A product of punctured curves can force many independent coordinates over a function field. On its own this operation can change the answers over number fields. We first construct two projective varieties \(A,W\) that agree on the arithmetic fields in part (ii) but satisfy \(A(k(W))=\varnothing\) and \(P_A\le P_W\). The disjoint union of \(A\) with the product of \(W\) and the punctured curves restores all those arithmetic answers. The absence of points on \(A\) persists over the function fields used to prove the lower bounds. The number of curve factors can then vary independently of the observations.

\paragraph{Relation to earlier work.}
For every nonempty finite-type \(X\), the invariant \(d_k(P_X)\) is the canonical dimension of \(X\) in the sense of the essential dimension of its class of point fields \cite[\S4]{Merkurjev}. The equality with minimum presentation dimension follows from \cite[Definition~6.7 and Corollary~6.23]{DDF}, taking no free variables and using a disjoint union of reduced affine charts. For smooth projective integral varieties one can minimize the image dimension of rational self-maps \cite[Example~1.4.2]{KM}. We give direct dimension arguments to account for arbitrary competing presentations.

The Laurent-series criterion for large fields is due to Pop \cite[Proposition~1.1]{Pop}, as recalled in \cite[\S1]{PP}. Our proper hull combines this criterion with resolution and specialization. The reduction to constant fields is related to the zero-dimensional descriptions over perfect pseudo-algebraically closed fields in \cite[Proposition~4.22]{DDF}. The density argument of \cite[proof of Proposition~1]{DF} also applies in the clopen subspace of algebraic fields containing a fixed number field. We give a direct proof of the closure formula by Hilbert irreducibility.

Solvability modulo primes has a long history \cite{Ax,vdD}. For integral polynomial systems, J\"arviniemi \cite[Theorem~1.2]{Jar} gives a single univariate polynomial with exactly the same set of rational primes of solvability. See also \cite{vD}. Frobenius descriptions of splitting and the distinction between common and elementwise fixed points appear in \cite[Proposition~3.7 and Lemma~3.9]{LS} and \cite[\S2]{LSS}. We use every smooth stratum, including strata in the singular locus, to recover an extremal predicate on all field extensions.

Krashen and Lieblich \cite[\S1]{KL} compare splitting over restricted classes of fields. We apply the incompressibility theorem of Karpenko and Merkurjev \cite{KM} after passing to a normal closure. Our use of curves builds on the recognition of coordinate subfields by Miller and Schoutens \cite{MS} and on the factorization lemma of Miller, Poonen, Schoutens and Shlapentokh \cite{MPSS}. The role of the projective pair in Section~\ref{sec:pair} is to retain the same arithmetic answers while these coordinate fields force exact lower bounds on dimension and component count.

\section{The proper hull and large fields}\label{sec:proper}

In this section \(k\) has characteristic zero. By Pop's theorem, \(K\) is large precisely when it is existentially closed in \(K((t))\). Fields with a nontrivial henselian valuation are large \cite{Pop,PP}. A point on a finite-type scheme can be expressed by an existential ring formula, using finitely many affine charts and replacing each inequation \(h\ne0\) by \(hy=1\) with an auxiliary variable. It follows that
\begin{equation}\label{eq:large}
                       P_X(K)=H_X(K)\qquad(K\text{ large}).
\end{equation}

\begin{lemma}[Specialization and a curve through a point]\label{lem:arc}
Suppose \(U\) is a dense open in a smooth proper integral \(k\)-scheme \(W\). For every extension \(K/k\),
\[
                U(K((t)))\ne\varnothing
                \quad\Longleftrightarrow\quad W(K)\ne\varnothing .
\]
\end{lemma}
\begin{proof}
A point on the left extends to \(W\) over \(K[[t]]\) by properness and yields a point on the right by reduction. Conversely fix \(w\in W(K)\). The complement of \(U_K\) has dimension strictly less than \(\dim W\) if it is nonempty. Every component of \(W_K\) has dimension \(\dim W\), so the open meets the component through \(w\). If \(w\in U_K\) use a constant point. Otherwise choose a nonzero local function at \(w\) vanishing on the complement near \(w\). It remains nonzero in the completion
\[
                 \widehat{\OO}_{W_K,w}\simeq K[[z_1,\ldots,z_e]] .
\]
Here \(e=\dim W\) by smoothness, and \(e>0\) since a dense open of a zero-dimensional integral scheme is the whole scheme. Take a vector \(v\in K^e\) at which the first nonzero homogeneous term of this series is nonzero. Such a vector exists since \(K\) is infinite. Substitution \(z_i=v_i t\) defines a map from the local ring to \(K[[t]]\). Its generic point lies in \(U_K\), proving the assertion.
\end{proof}

\begin{theorem}[Least proper enlargement]\label{thm:proper}
Stratify \(X_{\red}\) into finitely many smooth integral quasi-projective locally closed pieces \(U_i\) and choose smooth projective compactifications \(W_i\) of them. Then
\begin{equation}\label{eq:compact}
                       H_X=\bigvee_i P_{W_i}.
\end{equation}
This is the least proper predicate above \(P_X\). It is independent of the presentation and all choices. The operation \(H\) is monotone and idempotent and preserves finite meets and joins. For nonempty \(X\) one has \(d_k(H_X)\le d_k(P_X)\).
\end{theorem}
\begin{proof}
On each irreducible component first remove the other components and choose a nonempty smooth affine open in what remains. These opens are disjoint and open in \(X_{\red}\). Repeat on the reduced closed complement, using Noetherian induction. This gives the stated stratification even for nonseparated \(X\). Projective closure and resolution in characteristic zero, preserving the given smooth open, give the \(W_i\) \cite{Hir}. Every field-valued point factors through the reduced stratum containing its image. Lemma~\ref{lem:arc} on each stratum proves \eqref{eq:compact}.

The extension \(K\hookrightarrow K((t))\) gives \(P_X\le H_X\). If \(P_X\le P_Y\) with \(Y\) proper, then \(H_X(K)\) implies \(P_Y(K((t)))\), hence \(P_Y(K)\) by specialization. A proper predicate is itself fixed. All order and lattice assertions follow from evaluation over \(K((t))\). Starting with a presentation of minimum dimension gives the dimension bound because none of its compactified strata has larger dimension.
\end{proof}

\begin{cor}[What large fields determine]\label{cor:large}
For \(X,Y\) of finite type the following tests for implication are equivalent.
\begin{enumerate}
\item \(H_X\le H_Y\).
\item \(P_X(K)\) implies \(P_Y(K)\) for every large extension \(K/k\).
\item The same implication holds over all extensions admitting a nontrivial henselian valuation.
\item It holds over all \(K((t))\) with \(K/k\) arbitrary.
\end{enumerate}
The equivalences also hold for equality.
\end{cor}
\begin{proof}
Equation~\eqref{eq:large} gives (i) to (ii). The two successive restrictions give (iii) and (iv), since Laurent series fields are henselian. Statement (iv) is exactly (i) by \eqref{eq:hk}. Apply this in both directions for equality.
\end{proof}

For example, if \(X\) is projective integral with a smooth projective resolution \(\widetilde X\) that is an isomorphism over \(X^{\sm}\), then \(H_{X^{\sm}}=P_{\widetilde X}\), whereas \(H_X=P_X\). Replacing the resolution by any smooth projective birational model leaves its predicate unchanged, by the comparison below. This distinction matters when singular points supply additional fields of realization.

\subsection{A finite normal form}

A rational map in what follows need not be dominant. For smooth projective integral \(V,W\) write \(V\preceq W\) if \(V\dashrightarrow W\) over \(k\), and identify two objects when this holds in both directions. These classes are ordered by \(\preceq\). Write
\[
            \cdim_k V=\min_{\varphi:V\dashrightarrow V}
                           \dim\overline{\varphi(V)} ,
\]
where one takes the closure of the image on the domain of definition. This convention allows nontrivial finite constant fields.

\begin{theorem}[Antichain and dimension]\label{thm:normal}
For every nonempty \(X\) the proper hull has an expression \(H_X=\bigvee_{i=1}^s P_{W_i}\) in which the smooth projective integral \(W_i\) represent an antichain. This set of classes is unique. If \(H_Y=\bigvee_j P_{Z_j}\) is another such expression, then
\begin{align}
 H_X\le H_Y
     &\ \Longleftrightarrow\ \forall i\ \exists j\ (W_i\dashrightarrow Z_j),\label{eq:compare}\\
 d_k(H_X)&=\max_{1\le i\le s}\cdim_k W_i.\label{eq:dim}
\end{align}
The \(s\) fields \(k(W_i)((t))\) suffice to test the inclusion using \(P_X,P_Y\).
\end{theorem}
\begin{proof}
A rational map \(V\dashrightarrow W\) gives \(P_V\le P_W\) by Lang--Nishimura \cite[Theorem~3.6.11]{Poonen}. Equivalently, use Lemma~\ref{lem:arc} on its domain of definition and specialize in \(W\). This argument includes sources that cease to be integral after extension. Conversely, if \(P_V\le\bigvee_jP_{Z_j}\), evaluation at \(k(V)\) gives a point on some \(Z_j\), hence a rational map to it. This proves transitivity without composing partially defined maps, as well as \eqref{eq:compare}. In particular \(H_X(k(W_i))=1\). Testing \(P_X\le P_Y\) at \(k(W_i)((t))\) therefore asks exactly whether \(H_Y(k(W_i))=1\), as needed for the \(i\)-th map in \eqref{eq:compare}.

Starting from \eqref{eq:compact}, delete repeated classes and any class below another. If two resulting antichains represent the same predicate, for every \(i\) there are \(j,l\) with
\[
                    W_i\preceq Z_j\preceq W_l .
\]
Incomparability forces \(i=l\), and hence equality of the first two classes. Reversing the comparison gives uniqueness.

Choose a self-map of \(W_i\) with image closure \(D_i\) of dimension \(\cdim_k W_i\). The map to \(D_i\) and the inclusion into \(W_i\) give \(P_{D_i}=P_{W_i}\) by the same specialization argument. The source \(W_i\) is smooth, and properness alone suffices for the possibly singular target \(D_i\). The disjoint union of the \(D_i\) proves the upper bound in \eqref{eq:dim}.

Let \(Y'\) be any presentation of \(H_X\). A point of \(Y'\) over \(k(W_i)\) has an image with residue field \(L\subseteq k(W_i)\) satisfying \(\trdeg_k L\le\dim Y'\). Since \(Y'(L)\ne\varnothing\), some \(W_j\) has an \(L\)-point. Thus \(W_i\preceq W_j\), so \(j=i\). The \(L\)-point gives a rational self-map of \(W_i\) whose image has dimension at most \(\trdeg_k L\). This proves the lower bound for every \(i\).
\end{proof}

The empty predicate corresponds to the empty antichain. A nonempty proper predicate admits a smooth projective integral presentation precisely when its antichain has one member. The normal form specifies classes under mutual existence of maps, with no assertion of birational uniqueness.

\section{The regular hull and algebraic observations}\label{sec:regular}

We keep the characteristic-zero assumption. If \(U\) is integral of finite type over \(k\), its field of constants is the algebraic closure of \(k\) in \(k(U)\), a finite extension of \(k\).

\begin{theorem}[Least finite \'etale enlargement]\label{thm:regular}
Let \(F_i\) be the fields of constants of the smooth strata \(U_i\) of Theorem~\ref{thm:proper}. For every extension \(K/k\),
\begin{equation}\label{eq:constants}
        R_X(K)=\bigl[\text{some }F_i\text{ embeds over }k\text{ into }K\bigr].
\end{equation}
This is the least finite \'etale predicate above \(P_X\). Removing duplicates and fields containing a copy of another member gives a unique antichain up to \(k\)-isomorphism. One has \(R(H_X)=R_X\) and \(H_X\le R_X\).
\end{theorem}
\begin{proof}
Normality of \(U_i\) places \(F_i\) inside every local ring. Indeed its elements are integral over \(k\), and hence integral over those rings. This makes \(U_i\) an \(F_i\)-scheme, geometrically integral because \(k(U_i)/F_i\) is regular. If \(F_i\hookrightarrow K\), the function field of \(U_i\times_{F_i}K\) is a finitely generated regular extension of \(K\) and gives a point of \(X\). Conversely, any point in a regular extension \(E/K\) lands on some \(U_i\), giving a copy of \(F_i\) in \(E\). That copy is algebraic over \(k\), so is contained in \(K\).

Formula~\eqref{eq:constants} presents \(R_X\) by the finite \'etale scheme \(\coprod_i\Spec F_i\). Every finite \'etale predicate that holds over a regular extension \(E/K\) holds over \(K\), by the same descent of its finite field factors. Applying this to any such predicate above \(P_X\) gives minimality. For two lists of fields,
\[
   \bigvee_i P_{\Spec F_i}\le\bigvee_j P_{\Spec E_j}
   \quad\Longleftrightarrow\quad
   \forall i\ \exists j\ (E_j\hookrightarrow F_i).
\]
Test on \(F_i\) in one direction and compose embeddings in the other. Two-way embeddings of finite extensions give isomorphism by dimension, so the antichain argument of Theorem~\ref{thm:normal} applies.

Every finite \'etale scheme is proper, giving \(H_X\le R_X\) by minimality of \(H_X\). The inclusions \(P_X\le H_X\le R_X\) and idempotence of \(R\) give \(R(H_X)=R_X\).
\end{proof}

The regular hull preserves finite joins and meets. For a meet, the two given embeddings of constant fields in \(K\) give two geometrically integral \(K\)-varieties. The function field of their product supplies a common regular extension. The other direction follows by projection. Over any pseudo-algebraically closed field \(K\), every nonempty geometrically integral \(K\)-variety has a point, so the proof gives \(P_X(K)=R_X(K)\). In particular a geometrically integral \(X\) has \(R_X=1\), regardless of whether \(X(k)\) is empty.

\subsection{The topology on algebraic extensions}

Assume now that \(k\) is a number field and fix an algebraic closure \(\bar k\). Let \(\mathcal E_k\) be the set of intermediate fields \(k\subseteq K\subseteq\bar k\). Basic neighborhoods of \(K\) are
\[
       \mathcal U(K,L)=\{K'\in\mathcal E_k:K'\cap L=K\cap L\},
               \qquad L/k\text{ finite Galois in }\bar k.
\]
These sets are clopen. Intersections of finitely many neighborhood conditions are refined by taking the compositum of the control fields. We retain the fields themselves, since tests indexed only by degrees would lose the intersection conditions.

\begin{lemma}[Disjoint specialization]\label{lem:hilbert}
Let \(F\) be a number field, \(V/F\) a geometrically integral variety, and \(L/F\) a finite extension. There is a finite extension \(E/F\) linearly disjoint from \(L\) with \(V(E)\ne\varnothing\).
\end{lemma}
\begin{proof}
In dimension zero take \(E=F\). Otherwise choose a nonempty affine open \(\Spec A\) of \(V\) and a Noether normalization \(F[\mathbf t]\subseteq A\). The finite \(F[\mathbf t]\)-algebra \(A\otimes_F L\) is a domain. Its generic fiber is a finite separable field extension of \(F(\mathbf t)\). After localizing the polynomial ring at one nonzero element we may present the algebra by the monic irreducible polynomial of a primitive element. To see this, clear the denominators of the element, its minimal polynomial and the expressions for the algebra generators in a power basis.

Hilbert irreducibility over \(F\) \cite[Proposition~3.3.5 and Theorem~3.4.1]{Serre} gives an \(F\)-rational specialization in this open keeping the polynomial irreducible. Write \(E\) for the fiber algebra of \(A\) there. Then \(E\otimes_F L\) is a field. It follows that \(E\) is a field linearly disjoint from \(L\), and the fiber gives the desired point. This argument uses integrality of \(A\otimes_F L\) as a ring. Its spectrum need not be geometrically integral over \(F\).
\end{proof}

\begin{theorem}[Closure of the number-field locus]\label{thm:closure}
Write
\[
 \mathcal N_X=\{E\in\mathcal E_k:[E:k]<\infty,\ X(E)\ne\varnothing\},
 \qquad \mathcal A_X=\{K\in\mathcal E_k:X(K)\ne\varnothing\}.
\]
Then \(\mathcal A_X\) is open and
\begin{equation}\label{eq:closure}
       \overline{\mathcal N_X}=\overline{\mathcal A_X}
         =\{K\in\mathcal E_k:R_X(K)=1\},
\end{equation}
a clopen set. Moreover \(\mathcal A_X\) is closed if and only if \(P_X=R_X\) on all extensions of \(k\). If \(P_X\le P_Y\) on finite extensions of \(k\), then \(R_X\le R_Y\) on all extensions.
\end{theorem}
\begin{proof}
Every point over an algebraic extension descends to a finite extension, by using its coordinates in an affine chart. Containing a fixed finite subfield is clopen, so \(\mathcal A_X\) is open. Formula~\eqref{eq:constants} makes the right side of \eqref{eq:closure} a finite union of clopen sets since each \(F_i\) has finitely many embeddings into \(\bar k\). Together with \(P_X\le R_X\), this gives \(\overline{\mathcal N_X}\subseteq\overline{\mathcal A_X}\subseteq\{R_X=1\}\).

Suppose \(R_X(K)=1\), and choose an embedding \(F_i\hookrightarrow K\). Given \(\mathcal U(K,L)\), enlarge \(L\) to a finite Galois \(L'\) containing the embedded \(F_i\). Set \(F=K\cap L'\). Apply Lemma~\ref{lem:hilbert} over \(F\) to \(U_i\times_{F_i}F\) and \(L'/F\). Embedding the resulting field \(E\) into \(\bar k\) over \(F\), we have \(E\cap L'=F\) since \(E\otimes_F L'\) is a field and its multiplication map into \(\bar k\) is injective. Thus \(E\cap L=K\cap L\). This gives a member of \(\mathcal N_X\) in every basic neighborhood.

If \(\mathcal A_X\) is closed, every \(F_i\) in \eqref{eq:constants} carries an \(X\)-point. Such points extend along any embedding into any field, proving \(R_X\le P_X\). The converse follows from \eqref{eq:closure}. Finally, inclusion of finite-extension loci gives inclusion of their closures. Test the latter on the fields \(F_i\) and apply the finite-list criterion in Theorem~\ref{thm:regular}.
\end{proof}

The closure in \eqref{eq:closure} records exactly the regular hull. It can contain finite extensions that have no \(X\)-point. For a nonsplit conic the closure contains \(k\) itself, since the conic is geometrically integral. Thus recovery of \(R_X\) from number fields does not allow one to replace the original answers by \(R_X\) on those fields.

\section{What finite residue fields retain}\label{sec:frob}

Let \(k\) remain a number field. Choose a finite Galois extension \(L/k\) containing normal closures of the fields \(F_i\) in \eqref{eq:constants}. Put \(G=\Gal(L/k)\) and
\begin{equation}\label{eq:support}
       D_X=\coprod_i\operatorname{Hom}_k(F_i,L),\qquad
       C_X=\{g\in G:D_X^g\ne\varnothing\}.
\end{equation}
Thus \(C_X\) is a conjugation-stable union of subgroups. For an extension \(K/k\), embed \(L\) into a separable closure of \(K\), and let \(G_K\) denote the image in \(G\) of the absolute Galois group of \(K\). Up to conjugacy, \(G_K=\Gal(L/L\cap K)\), by Galois correspondence. Define
\begin{equation}\label{eq:saturation}
   R_X(K)=[D_X^{G_K}\ne\varnothing],\qquad
   S_X(K)=[G_K\subseteq C_X].
\end{equation}
The first identity restates \eqref{eq:constants}. It asks for one embedding fixed by the whole subgroup. The second allows different elements to fix different embeddings.

\begin{prop}[Good-prime support]\label{prop:good}
Fix a model \(\mathcal X\) over \(\Spec\OO_k\setminus T\) for a finite set \(T\) of finite places. Write \(\kappa_v^{(m)}\) for the degree-\(m\) extension of the residue field at a finite place \(v\). Outside one finite set of places, for every \(m\ge1\),
\begin{equation}\label{eq:frobenius}
       \mathcal X(\kappa_v^{(m)})\ne\varnothing
          \quad\Longleftrightarrow\quad \Frob_v^m\in C_X .
\end{equation}
At each such \(v\), for \emph{any} extension \(K/\kappa_v\) there is a point over \(K\) exactly when there is one over some finite subextension of \(K/\kappa_v\). The subset \(C_X\), compared by inverse image in common Galois extensions, is independent of the choices and is determined by the answers for \(m=1\) outside any finite set.
\end{prop}
\begin{proof}
After excluding finitely many places, the stratification, its maps to the spectra of the \(F_i\), and the finite \'etale schemes of constants all spread out. More explicitly, spread the finite list of locally closed immersions and discard the images of any overlaps and of the uncovered constructible subset of the model. These images are constructible subsets of the base missing its generic point, hence finite. The same argument applied to the nonsmooth locus and to loci of incorrect relative dimension lets us assume smoothness of each stratum over the corresponding ring of constants in its generic relative dimension. After further shrinking, the fibers are geometrically integral \cite[Tags 0559 and 0578]{Stacks}.

Fix finite affine open covers of these models of the strata. Their equations have bounded numbers of variables, numbers of equations and degrees. Discard also the places ramified in \(L\). For an extension \(K/\kappa_v\), a point on a stratum gives a point on its finite scheme of constants. The latter factors through a finite field \(l\subseteq K\) over \(\kappa_v\). Conversely, given such a point of the constants over \(l\), take a nonempty chart \(V\) of the selected geometrically integral fiber over \(l\). If its dimension \(e\) is zero it is a point. Otherwise, with \(Q=|l|\), the uniform Lang--Weil estimate \cite{LW} gives
\[
                     \#V(l)=Q^e+O(Q^{e-1/2}).
\]
The implied constant depends only on the indicated bounds. Since \(Q\ge|\kappa_v|\), removing a single finite set of small places suffices for all \(l\). We have obtained a point of the stratum over a finite subextension. For \(K=\kappa_v^{(m)}\), the existence of a point on the constants is exactly the fixed-point condition for \(\Frob_v^m\) on \(D_X\). This proves \eqref{eq:frobenius}.

Enlarging \(L\) replaces \(C_X\) by its inverse image. Two models of the same generic fiber become isomorphic after discarding finitely many places by spreading out the generic isomorphism and its inverse. Chebotarev density \cite{Neukirch} realizes every conjugacy class in a common control group at infinitely many places. Thus the \(m=1\) answers determine the support. Alternatively, for predicates with different presentations, Theorem~\ref{thm:regular} gives the same irredundant fields, and removing a redundant factor cannot change the union of their conjugate stabilizers.
\end{proof}

\begin{remark}[The exceptional set depends on the models]\label{rem:bad}
For a prime \(p\equiv3\bmod 4\), the orders \(\Z[i]\) and \(\Z[pi]\) in \(\Q(i)\) give finite flat models of the same generic fiber. At \(p\) their reductions are respectively \(\mathbb F_{p^2}\) and \(\mathbb F_p[t]/(t^2)\). Only the second spectrum has an \(\mathbb F_p\)-point. Thus a common exceptional set for all models of this generic fiber is impossible.
\end{remark}

\begin{theorem}[Saturation of the support]\label{thm:sat}
The predicate \(S_X\) is finite \'etale and has support \(C_X\). It is the greatest finite-type predicate with this support. In particular \(P_X\le H_X\le R_X\le S_X\), and all four have the same good-prime support. The operation \(S\) is idempotent, monotone and preserves meets.
\end{theorem}
\begin{proof}
Let \(M\) range over representatives of the conjugacy classes of subgroups maximal under inclusion among those contained in \(C_X\). Then
\begin{equation}\label{eq:maximal}
                    S_X=\bigvee_M P_{\Spec L^M}.
\end{equation}
Indeed, \(G_K\subseteq C_X\) exactly when \(G_K\) is contained in a conjugate of such an \(M\). This is the condition for an embedding \(L^M\hookrightarrow K\). Every \(g\in C_X\) lies in a stabilizer contained in \(C_X\), so the union of all conjugates of the \(M\)'s is exactly \(C_X\). This also covers the empty support by the empty union.

Equations~\eqref{eq:saturation} give \(R_X\le S_X\), and \(R(H_X)=R_X\) gives equality of supports throughout the chain. If \(Y\) has this same support, compare in a common control field. The image of \(G_K\) under restriction is exactly the group used in the smaller control field. Thus \(S_Y=S_X\), and \(P_Y\le S_X\). Idempotence follows. If \(P_X\le P_Y\), then \(R_X\le R_Y\) by minimality, so the finite-list criterion gives \(C_X\subseteq C_Y\). Finally \eqref{eq:frobenius} gives the intersection rule for products, and subgroup containment commutes with intersection.
\end{proof}

\begin{example}[All three steps on a smooth affine integral curve]\label{ex:strict}
Let \(L\subset\mathbb C\) be the splitting field over \(\Q\) of \(x^4-x+1\).
Modulo \(2\) the polynomial has no root and is not divisible by \(x^2+x+1\). Modulo \(3\) it has just one root, which is simple, so the remaining factor is an irreducible cubic. Frobenius permutations at these two primes give a four-cycle and a three-cycle. The group has order divisible by \(12\) and contains an odd permutation, hence is \(S_4\). The polynomial has no real roots, so complex conjugation \(c\) is a double transposition. Let \(V\) be the normal Klein four subgroup and set
\[
        E=L^{\langle c\rangle}\subset\mathbb R,\qquad
        F=L^V,\qquad M=E(\sqrt{-1}).
\]
Thus \([E:\Q]=12\) and \([F:\Q]=6\). Write \(P_E=P_{\Spec E}\) and similarly for \(F\).

Let \(C\) be the smooth projective model of \(y^2=-(x^6+1)\). This genus-two curve has no real points, including at infinity, where the equation in \(y/x^3\) specializes to \(z^2=-1\). It has the \(M\)-point \((0,\sqrt{-1})\). The images of all \(M\)-points form a finite nonempty set of closed points by Faltings' theorem \cite{Faltings}. Delete them to obtain the affine open \(U\). Now
\[
    X=U\times_{\Q}\Spec E
\]
is a smooth affine integral curve over \(\Q\), since \(U\) is geometrically integral. By the product formulas and the description of the constant field,
\[
       P_X=P_U\wedge P_E,\qquad H_X=P_C\wedge P_E,\qquad
       R_X=P_E,\qquad S_X=P_F .
\]
Indeed, the union of the conjugates of \(\langle c\rangle\) is exactly \(V\), giving the last equality by \eqref{eq:maximal}. We have \(U(M)=\varnothing\), \(C(E)=\varnothing\), and \(E\) cannot embed in \(F\). These obstructions give the three rows below.
\[
\begin{array}{c@{\qquad}cccc}
\toprule
 K & P_X & H_X & R_X & S_X\\
\midrule
 M   &0&1&1&1\\
 E   &0&0&1&1\\
 F   &0&0&0&1\\
\bottomrule
\end{array}
\]
The example has the least possible dimension, since a finite-type zero-dimensional scheme over a field is finite and hence proper. Geometric integrality over \(\Q\) would force \(R_X=S_X=1\).
\end{example}

The operation \(S\) need not preserve joins. For the quadratic subfields of \(\Q(\sqrt2,\sqrt3)\) each subgroup of index two is normal, so \(S\) fixes each field predicate. Their join fails at \(\Q\), but its saturation is true everywhere since these three subgroups cover the Galois group.

Together with Theorem~\ref{thm:proper}, Corollary~\ref{cor:large} and Theorems~\ref{thm:regular} and~\ref{thm:closure}, these results prove Theorem~\ref{thm:hier}.

\section{Two projective varieties with the same arithmetic answers}\label{sec:pair}

We turn to Theorem~\ref{thm:main}. For this section call a field an \emph{arithmetic test field} if it is algebraic over \(k\) or is supplied with a \(k\)-embedding of some \(k_v\). The second class includes arbitrary transcendental extensions of \(k_v\). We check them directly. In particular, no assumption of largeness is made on arbitrary extensions of \(k_v\).

We use the following facts about conics and quaternion algebras \cite{GS,Voight}. A conic has a point precisely when its quaternion class vanishes. Over a number field such a class is specified by a finite even set of noncomplex places, with local invariant \(1/2\) there and zero elsewhere. Every such set occurs. Thus \(0<|\Delta(B)|<\infty\) is even. We also use the following consequence of \cite[Theorem~2.1 and Corollary~2.7]{KM}.

\begin{lemma}[Incompressibility of a product of conics]\label{lem:km}
Let \(D_1,\ldots,D_r\) be conics over a field of characteristic zero with linearly independent classes in the \(2\)-torsion of its Brauer group. Every rational self-map of their product is dominant.
\end{lemma}
\begin{proof}
In the subgroup generated by the classes, every nonzero element has index at least two. The given classes form a basis all of whose indices equal two. This is therefore a minimal basis in the sense of Karpenko and Merkurjev. Their result on products of Severi--Brauer varieties gives canonical dimension \(\sum_{i=1}^r(2-1)=r\), the dimension of the product.
\end{proof}

\begin{prop}[Projective pair]\label{prop:pair}
For \(k,B,a,b\) as in Theorem~\ref{thm:main}, there are smooth projective geometrically integral, geometrically rational varieties \(W,A\) with
\begin{align}
 \dim W=\cdim_k W&=a,\qquad \dim A=\cdim_k A=b,\label{eq:pairdim}\\
 P_A&\le P_W,\qquad A(k(W))=\varnothing.\label{eq:pairsep}
\end{align}
Both predicates equal \(P_B\) on all arithmetic test fields.
\end{prop}

\begin{proof}
\emph{Choice of extensions.}
Put \(\Delta=\Delta(B)\). Choose a degree-\(a\) field extension \(E/k\) in which every place in \(\Delta\) splits completely. For \(a=1\) use \(k\). Otherwise, at each of the indicated places choose a monic polynomial of degree \(a\) with distinct roots in \(k_v\). This condition is open in the coefficients by Hensel's lemma or continuity of simple real roots. Impose Eisenstein conditions at one more finite place. Weak approximation on the coefficients produces an irreducible polynomial with the required splitting. When \(|\Delta|=2\), use the same argument to choose a quadratic extension \(E'/E\) split at all the places over \(\Delta\).

\emph{A variety for each extension.}
For \(F=E\), and also for \(F=E'\) when present, select one place \(w_v(F)\) over each \(v\in\Delta\). Make the selections compatible under restriction. Let \(\gamma_F\) be the quaternion class over \(F\) ramified exactly at the selected places, let \(D_F\) be its conic, and form the Weil restriction
\[
       Y_F=\Res_{F/k}D_F,\qquad Y_F(K)=D_F(F\otimes_k K).
\]
Over a normal closure \(N/k\) of \(F\) this is the product of the conjugate conics indexed by the \(k\)-embeddings \(\sigma:F\hookrightarrow N\). The Weil restriction exists by \cite[\S7.6]{BLR}. The anticanonical bundle pulls back to the exterior product of the ample anticanonical bundles of the conics, so it is ample by descent. Properness also descends. In particular \(Y_F\) is smooth, projective, geometrically integral and geometrically rational of dimension \([F:k]\).

\emph{The arithmetic comparison.}
For \(v\notin\Delta\) the conic splits over every factor of \(F\otimes_k k_v\). For \(v\in\Delta\) all factors are \(k_v\), and exactly one has the same nonzero class as \(B_{k_v}\). Consequently
\begin{equation}\label{eq:local}
           P_{Y_F}(K)=P_B(K)\qquad\text{for every }K/k_v .
\end{equation}
For a finite extension \(L/k\), the algebra \(F\otimes_k L\) is a product of number fields. The Hasse principle for conics over each factor says that \(Y_F(L)\ne\varnothing\) precisely when \(Y_F(L_u)\ne\varnothing\) for all places \(u\) of \(L\). By \eqref{eq:local} and the same principle for \(B_L\), this is equivalent to \(B(L)\ne\varnothing\). Descent of individual points to finite extensions proves the assertion for all algebraic extensions.

\emph{Independence after passage to \(N\).}
Each \(v\in\Delta\) splits completely in \(N\), since every embedding of \(F\) into an algebraic closure of \(k_v\) has image in \(k_v\). Fix \(u\mid v\) on \(N\). Restricting \(u\) along the embeddings \(\sigma:F\hookrightarrow N\) gives a bijection with the places of \(F\) above \(v\). Indeed the completion at \(u\) is \(k_v\), and each place of \(F\) over \(v\) has local degree one. Thus precisely one of the classes \(\sigma_*\gamma_F\) has nonzero invariant at \(u\). For every \(\sigma\) and every \(v\in\Delta\) there is at least one such \(u\) for that \(\sigma\), by extension of places. The conjugate classes have disjoint nonempty supports, hence are linearly independent over \(\mathbb F_2\). Lemma~\ref{lem:km} gives \(\cdim_N (Y_F)_N=[F:k]\). A nondominant rational self-map over \(k\) would remain nondominant over \(N\). This proves the same equality over \(k\).

Set \(W=Y_E\). We now construct \(A\).

\emph{At least four ramified places.}
Take a two-element subset \(\Delta_0\subsetneq\Delta\) and a conic \(D/k\) ramified precisely there. Put \(A=W\times_k D\). At each completion the class of \(D\) is either zero or that of \(B\). By the local comparison and the Hasse principle as above, \(P_B\le P_D\) on the arithmetic test fields. This proves the required agreement for \(A\). Projection gives \(P_A\le P_W\) on all fields.

Over the normal closure of \(E\) the class of \(D_N\) is independent of the conjugates of \(\gamma_E\). Indeed, at the places above a single \(v\in\Delta_0\) it has invariant \(1/2\) everywhere. Any expression for it as a sum of conjugates must therefore use every conjugate, by the disjointness just proved. But this sum also has invariant \(1/2\) everywhere above any \(v'\in\Delta\setminus\Delta_0\), where \(D_N\) is split. Lemma~\ref{lem:km} now gives \(\cdim_k A=a+1\).

\emph{Two ramified places.}
Put \(A=Y_{E'}\), which already has the required arithmetic values and canonical dimension \(2a\). To compare on all fields use
\begin{equation}\label{eq:cor}
              \operatorname{Cor}_{E'/E}(\gamma_{E'})=\gamma_E .
\end{equation}
Indeed, corestriction for finite separable extensions commutes with scalar extension, with the transfer from a product given by the sum over its factors \cite{GS,Neukirch}. Away from \(\Delta\) the local classes upstairs are all zero. Above \(\Delta\) the local extensions split completely, so we just add the two local classes. By compatibility of the chosen places this gives the local classes of \(\gamma_E\) everywhere. The local-global theorem for the Brauer group proves \eqref{eq:cor}. Now base change \eqref{eq:cor} to each field factor \(T\) of \(E\otimes_k K\). A point of \(A(K)\) splits \(\gamma_{E'}\) over every factor of \(E'\otimes_E T\). Equation~\eqref{eq:cor} then splits \(\gamma_E\) over \(T\). This gives \(W(K)\ne\varnothing\).

Finally, a point of \(A\) over \(k(W)\) would give a rational map \(W\dashrightarrow A\). By \eqref{eq:compare} we would have \(P_W\le P_A\), hence equality. This contradicts \eqref{eq:dim} because \(a<b\).
\end{proof}

\section{Recovering the dimension over function fields}\label{sec:dimension}

We need to ensure that adjoining the curve coordinates neither creates a point on \(A\) nor lowers the cost of realizing \(W\). A specialization with a prescribed residue field controls both issues.

\begin{lemma}[Specialization with parameters]\label{lem:valuation}
Let \(W,T\) be smooth geometrically integral \(k\)-varieties with \(W\) projective and \(T(k)\ne\varnothing\). Write \(F_0=k(T)\) and \(F=k(W\times T)\).
\begin{enumerate}
\item For every proper \(k\)-scheme \(A\), a point in \(A(F)\) implies a point in \(A(k(W))\).
\item If \(F_0\subseteq L\subseteq F\) and \(W(L)\ne\varnothing\), then
\[
                    \trdeg_{F_0}L\ \ge\ \cdim_k W .
\]
In particular \(\cdim_{F_0}W_{F_0}=\cdim_k W\).
\end{enumerate}
\end{lemma}
\begin{proof}
Choose a rational point of \(T\) and regular parameters \(t_1,\ldots,t_r\) there. The completions at this point over \(k\) and \(k(W)\) give compatible embeddings
\[
 F_0\hookrightarrow k((t_1))\cdots((t_r)),\qquad
 F\hookrightarrow k(W)((t_1))\cdots((t_r)).
\]
Indeed, the completed local rings are the corresponding power series rings in the same parameters, and taking fractions gives these embeddings. Compose the successive valuations, starting with \(t_r\), and restrict to \(F\). The residue fields on \(F_0\) and \(F\) are exactly \(k\) and \(k(W)\), since each contains its indicated constant field. When \(r=0\) use the trivial valuation. The valuative criterion for \(A\) proves (i).

For an intermediate \(L\), its residue field \(\ell\) lies in \(k(W)\), and
\[
                    \trdeg_k\ell\le\trdeg_{F_0}L .
\]
Indeed, lift any finite algebraically independent family of residues to the valuation ring of \(L\). In a putative polynomial relation over \(F_0\), divide by a coefficient of least value. Reduction would give a nonzero polynomial relation over \(k\), a contradiction. A point of \(W(L)\) specializes to \(W(\ell)\). Its extension to \(k(W)\) gives a rational self-map of \(W\) with image of dimension at most \(\trdeg_k\ell\). This proves (ii). Apply it to the field of the image of a rational self-map over \(F_0\) for one inequality in the last assertion. Base change of a minimizing self-map over \(k\) gives the other.
\end{proof}

\subsection{Curves that single out coordinates}

Take pairwise geometrically nonisomorphic smooth projective genus-two curves \(C_j/k\), \(j\in\N\), each with a rational point. For example, use smooth projective models of
\[
             y^2=x(x-1)(x-2)(x-3)(x-\lambda),
                 \qquad \lambda\in\Q\setminus\{0,1,2,3\}.
\]
The branch point at infinity is rational. The canonical double cover of a genus-two curve is unique up to a change of coordinate on \(\PP^1\). Only finitely many parameters give a prescribed geometric isomorphism class. Indeed a projective change of coordinate sending \(0,1,\infty\) to three members of a fixed branch set has finitely many choices, and then \(\lambda\) has finitely many choices. This gives the asserted sequence. Set
\[
                         U_j=C_j\setminus C_j(k).
\]
Only finitely many points are removed by Faltings' theorem \cite{Faltings}. Thus \(U_j(k)=\varnothing\) while \(H_{U_j}=P_{C_j}=1\).

For products of curves, the embedding and image-field statements below are the mechanism of Miller and Schoutens \cite[Proposition~2.9 and Theorem~2.11]{MS}. Here we must also account for the factor \(W\) and the deleted points.

\begin{lemma}[Coordinate fields]\label{lem:coordinates}
Let \(W\) be as in Proposition~\ref{prop:pair}. For a finite set \(D\subset\N\) put \(T_D=\prod_{j\in D} C_j\) and \(F_D=k(W\times T_D)\). Then
\[
                 U_j(F_D)\ne\varnothing\quad\Longleftrightarrow\quad j\in D .
\]
Every such point induces an embedding of \(k(C_j)\) into \(F_D\) with image exactly the subfield given by the \(j\)-th projection.
\end{lemma}
\begin{proof}
A point gives a rational map \(W\times T_D\dashrightarrow C_j\). It cannot be constant, since \(k\) is algebraically closed in \(F_D\) and all \(k\)-points have been deleted. By the product factorization lemma \cite[Lemma~A.3]{MPSS}, it factors through a projection onto one factor. No nonconstant map from \(W\) is possible. Over \(\bar k\) it would give a nonconstant rational map from projective space to \(C_j\). A line joining two points of its domain with distinct images would yield a nonconstant morphism from \(\PP^1\), contradicting Riemann--Hurwitz.

A nonconstant map \(C_i\dashrightarrow C_j\) extends to a morphism. Riemann--Hurwitz forces degree one because both genera are two. Thus \(i=j\) and the map is an automorphism. Composing a projection with an automorphism leaves its image field unchanged. Conversely the generic point of each indicated projection belongs to \(U_j\).
\end{proof}

\subsection{Construction and lower bound}\label{sec:lower}

Take the pair \(A,W\) of Proposition~\ref{prop:pair}. Put \(h=b-a\). For every finite \(I\subset\N\) define
\begin{align}
 D(I)&=\{1,\ldots,h\}\cup\{h+i:i\in I\}, \nonumber\\
 X_I&= A\ \amalg\ \left(W\times\prod_{j\in D(I)}U_j\right),
             \qquad F_I^*=F_{D(I)} .\label{eq:family}
\end{align}
The first \(h\) curves make the second component have dimension \(b\) already for \(I=\varnothing\). The other curves add one dimension each.

For every \(I\) the inclusions \(P_A\le P_{X_I}\le P_W\) prove arithmetic agreement. By preservation of joins and meets,
\[
                    H_{X_I}=P_A\vee P_W=P_W.
\]
This proves agreement on large fields. Geometric integrality of \(W\) gives \(R_{X_I}=R_W=1\), and hence \(S_{X_I}=1\).

The product \(T_{D(I)}\) has a \(k\)-point. Lemma~\ref{lem:valuation}(i) and \eqref{eq:pairsep} imply \(A(F_I^*)=\varnothing\). As \(W(F_I^*)\ne\varnothing\), Lemma~\ref{lem:coordinates} gives the exact test
\begin{equation}\label{eq:orderwitness}
                       P_{X_J}(F_I^*)=1
                \quad\Longleftrightarrow\quad J\subseteq I.
\end{equation}
Thus \(P_{X_I}\le P_{X_J}\) forces \(J\subseteq I\). Conversely, this containment gives the implication over every field by forgetting the extra coordinates.

Now let \(Y\) be \emph{any} presentation of \(P_{X_I}\). By \eqref{eq:orderwitness} it has an \(F_I^*\)-point. Its image point has residue field \(L\subseteq F_I^*\) satisfying
\[
             \trdeg_k L\le\dim Y,\qquad X_I(L)\ne\varnothing .
\]
The point on \(X_I\) must use the second component since \(A(F_I^*)=\varnothing\). Thus \(W(L)\ne\varnothing\), and each \(U_j(L)\) for \(j\in D(I)\) has a point. Extending these points to \(F_I^*\) and applying Lemma~\ref{lem:coordinates} shows that \(L\) contains the specified coordinate subfields. Their compositum is \(k(T_{D(I)})\), since functions on affine product charts are generated by the factors. Lemma~\ref{lem:valuation}(ii) gives
\[
 \dim Y\ \ge\ \trdeg_k L
       = |D(I)|+\trdeg_{k(T_{D(I)})}L
       \ \ge\ |D(I)|+a=b+|I| .
\]
The presentation \eqref{eq:family} attains this bound. Theorem~\ref{thm:normal} gives \(d_k(P_W)=a\). This proves parts (i)--(iii) of Theorem~\ref{thm:main}.

One further consequence is that the degrees of finite extensions carrying a point are exactly the positive even integers for every member of the family. Indeed, such extensions split \(B\) and therefore have degree divisible by its index two. Conversely a quadratic maximal subfield of its quaternion algebra splits \(B\), and that subfield has extensions of every positive degree by Eisenstein's criterion.

\begin{example}\label{ex:two}
Take \(a=2\) and \(|\Delta(B)|=4\), so \(h=1\). The predicate of \(W\) has dimension two, that of \(X_\varnothing\) has dimension three, and those of \(X_{\{1\}}\) and \(X_{\{2\}}\) both have dimension four. The field \(k(W\times C_1\times C_2)\) separates the first singleton from the second. Replacing \(C_2\) by \(C_3\) reverses the answers. Thus even specifying the intrinsic dimension in addition to the observations need not identify the predicate.
\end{example}

\subsection{Counting components at the minimum dimension}

Even if the minimum dimension is known, the observations give no bound on how many components of that dimension may be needed. For a nonzero predicate \(P\), put \(n=d_k(P)\) and define
\[
     q_k(P)=\min_{\substack{P_Y=P\\\dim Y=n}}
       \#\{\text{irreducible components of }Y\text{ of dimension }n\}.
\]
Components are counted over \(k\).

\begin{prop}[A prescribed number of components]\label{prop:count}
Let \(\mathcal I\) consist of \(r\ge1\) distinct finite subsets of \(\N\), each of cardinality \(m\ge1\). The predicate \(P=\bigvee_{I\in\mathcal I}P_{X_I}\) has the same observations as \(P_W\) on the fields in Theorem~\ref{thm:main}(i),(ii), and
\[
                        d_k(P)=b+m,\qquad q_k(P)=r .
\]
\end{prop}
\begin{proof}
A presentation is obtained by retaining one copy of \(A\) and all \(r\) products in \eqref{eq:family}. Each product is geometrically integral of dimension \(n=b+m\), while \(\dim A=b<n\). This gives the agreement and the required upper bounds.

Suppose \(P_Y=P\). For each \(I\in\mathcal I\) choose an \(F_I^*\)-point of \(Y\) with image \(y_I\) and residue field \(L_I\subseteq F_I^*\). At least one \(X_J\) has an \(L_I\)-point. Extending to \(F_I^*\) forces \(J\subseteq I\) by \eqref{eq:orderwitness}, so \(J=I\) by equal cardinalities. The lower-bound argument in Section~\ref{sec:lower} applies to \(L_I\) and gives \(\trdeg_k L_I\ge n\).

Thus \(\dim Y\ge n\). At equality each \(y_I\) is the generic point of an \(n\)-dimensional component, since the dimension of its closure is \(\trdeg_k L_I\). If \(y_I=y_J\), the common residue field carries points of both \(X_I\) and \(X_J\). Using its embedding into \(F_I^*\) once more gives \(J=I\). The \(r\) generic points must therefore be distinct, proving the lower bound for \(q_k\).
\end{proof}

For \(|\Delta(B)|\ge4\) and any \(n\ge a+2\), take \(m=n-a-1\). There are arbitrarily many distinct \(m\)-element sets. For instance, in Example~\ref{ex:two} the join of the two singleton predicates has dimension four and requires two four-dimensional components in every presentation of that dimension.

\section{Affine presentations and flat models}\label{sec:models}

The disjoint union in \eqref{eq:family} makes the alternatives transparent. An affine instance of pinching \cite{Ferrand} gives the same answers on a single geometrically integral variety. We include the ring construction to check its effect on points over arbitrary fields.

\begin{prop}[An affine presentation]\label{prop:affine}
Suppose a finite-type \(k\)-scheme \(Y\) admits a morphism from a nonempty geometrically integral \(k\)-variety. Then it has the same point predicate as a geometrically integral affine \(k\)-variety.
\end{prop}
\begin{proof}
Replace \(Y\) by the disjoint union of a finite affine open cover. This preserves its predicate. Shrink the source of the given morphism to a nonempty affine open mapping into one chosen chart. We now have \(Y=\Spec B_0\) and a morphism \(Z\to Y\) with \(Z\) geometrically integral and affine.

Choose a closed point of \(Z\) with residue field \(M\), finite over \(k\). For sufficiently large \(s\) embed \(Y_M\) as a closed subscheme of the fiber \(\A_M^s\) of \(V=Z\times\A_k^s\) above that point. Write \(V=\Spec R\), and let \(\mathfrak a\) be the ideal of \(Y_M\) in \(R\). Define
\[
       R'= \{r\in R:r\bmod\mathfrak a\in B_0\otimes 1
                      \subset R/\mathfrak a=B_0\otimes_k M\}.
\]
Then \(R'/\mathfrak a=B_0\). Lifts of a finite set of \(B_0\)-module generators of \(B_0\otimes_k M\), together with \(1\), generate \(R\) over \(R'\) since \(\mathfrak a\subset R'\). By the Artin--Tate lemma, \(R'\) is a finite-type \(k\)-algebra. After extension to \(\bar k\) it is still a subring of the domain \(R\otimes_k\bar k\) by flatness, so \(Y'=\Spec R'\) is geometrically integral.

The closed subscheme defined by \(\mathfrak a\) in \(Y'\) is \(Y\). For any \(f\in\mathfrak a\), we have \(R'_f=R_f\) since \(fR\subseteq\mathfrak a\). Thus every field-valued point off this closed subscheme lifts to \(V\), whence it gives a point on \(Z\) and then on \(Y\). Conversely every point of \(Y\) is a point of \(Y'\). This proves equality of the predicates.
\end{proof}

In our constructions \(W\) itself or the component \(A\) gives the source required in Proposition~\ref{prop:affine}, including for the joins in Proposition~\ref{prop:count}. This operation may introduce singularities or raise the dimension. In fact, if \(q_k(P)>1\), every integral presentation has dimension strictly greater than \(d_k(P)\).

\begin{prop}[A flat model with points in all residues]\label{prop:flat}
Let \(Y=\Spec B_0\) be a nonempty affine scheme of finite type over a number field \(k\). There is a flat affine model of finite type over all of \(\OO_k\) with a point over every residue field if and only if \(S_Y=1\). If \(Y\) is integral, the model can be taken integral.
\end{prop}
\begin{proof}
Necessity follows from Proposition~\ref{prop:good} and Theorem~\ref{thm:sat}. Conversely, fix a closed point of \(Y\) with residue field \(M\), finite over \(k\), and let \(\epsilon:B_0\to M\) denote evaluation. Choose \(k\)-algebra generators \(y_1,\ldots,y_s\) of \(B_0\). Multiplying them by a common nonzero element of \(\OO_k\), we may assume \(\epsilon(y_i)\in\OO_M\) for every \(i\). Form the subalgebra
\[
                        R=\OO_k[y_1,\ldots,y_s]\subset B_0 .
\]
By full support, only finitely many finite places \(v\) have \((\Spec R)(\kappa_v)=\varnothing\). Choose a nonzero \(\lambda\in\OO_k\) divisible by the prime ideals of all of them, using \(\lambda=1\) if there are none. Set
\[
                   R'=\OO_k[\lambda y_1,\ldots,\lambda y_s]\subset B_0 .
\]
Then \(R'\otimes_{\OO_k} k=B_0\). The ring \(R'\) is torsion free as an \(\OO_k\)-module, hence flat over the Dedekind domain \(\OO_k\) \cite[Tag 0AUW]{Stacks}. It is a domain if \(B_0\) is a domain.

Outside the divisors of \(\lambda\) we have \(R'[1/\lambda]=R[1/\lambda]\), so the required points persist. For any \(v\mid\lambda\), including any extra prime divisor, choose \(w\mid v\) in \(M\). The image of
\[
                        R'\xrightarrow{\epsilon}\OO_M\longrightarrow\kappa_w
\]
is precisely \(\kappa_v\). Each generator \(\lambda y_i\) maps to zero and the coefficients map onto \(\kappa_v\). This gives a point over the required residue field, even when \(\kappa_w\ne\kappa_v\).
\end{proof}

All the predicates in Theorem~\ref{thm:main} and Proposition~\ref{prop:count} have \(S=1\). Applying the two propositions of this section in order proves the model assertions and completes the proof of Corollary~\ref{cor:range}. These models agree over every extension of every residue field. In particular, over \(\Z\) they agree over every field of positive characteristic. The statement concerns a choice of model, as illustrated by Remark~\ref{rem:bad}, and imposes no smoothness condition on its special fibers.

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}